\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Counterexample to Laguerre Interpolation for Zero-Diminishing Sequences},pdfauthor={Sayed Barez},
  pdfsubject={Karlin's problem on real zeros and diagonal operators}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\allowdisplaybreaks[2]
\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\LP}{\mathcal{LP}_{+}^{\,2}}
\newcommand{\dd}{\,d}
\DeclareMathOperator{\Wr}{Wr}
\title{A Counterexample to Laguerre Interpolation\\for Zero-Diminishing Sequences}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The sequence $\gamma_0=511/512$, $\gamma_n=(8n)!$ for $n\ge1$, defines a diagonal operator on real polynomials that never increases the number of real zeros counted with multiplicity. It admits no representation $\gamma_n=\gamma_0/\Phi(n)$ by a normalized Laguerre--Pólya function with only negative zeros. This answers the existence question posed by Karlin in 1968. The same conclusion holds whenever $0<|\gamma_0-1|<1/352$ and the positive-index terms are unchanged. The proof gives a lower bound for a family of Wronskians that is uniform in the size of the determinant. The obstruction to interpolation is an atom at zero in the moment measure of the logarithmic second differences.
\end{abstract}

\section{Karlin's question}\label{sec:intro}

Let $Z_{\R}(P)$ count the real zeros of a nonzero real polynomial $P$ with
multiplicity. A positive sequence $\gamma=(\gamma_n)_{n\ge0}$ is
\emph{zero-diminishing} if its diagonal operator satisfies
\begin{equation}\label{eq:zd}
 T_\gamma\left(\sum_{n=0}^d a_n x^n\right)
     =\sum_{n=0}^d\gamma_n a_n x^n,\qquad
 Z_{\R}(T_\gamma P)\le Z_{\R}(P)
\end{equation}
for every such $P$. We follow Bakan and Ruscheweyh
\cite[pp.~2665--2666]{br} and write $\LP$ for the functions
\begin{equation}\label{eq:lp}
 \Phi(z)=e^{-az^2+bz}\prod_j(1+z/\alpha_j)e^{-z/\alpha_j},
 \qquad a\ge0,\quad b\in\R,\quad
 \alpha_j>0,\quad \sum_j\alpha_j^{-2}<\infty .
\end{equation}
The product may be finite or empty. In particular $\Phi(0)=1$.
Laguerre's theorem gives \eqref{eq:zd} whenever
$\gamma_n=\gamma_0/\Phi(n)$ for some $\Phi\in\LP$.
Karlin \cite[p.~382]{karlin} asked whether there exist zero-diminishing
sequences outside this class.

\begin{thm}\label{th:main}
The sequence
\begin{equation}\label{eq:example}
             \gamma_0=\frac{511}{512},\qquad
             \gamma_n=(8n)!\quad(n\ge1)
\end{equation}
is zero-diminishing and admits no representation
$\gamma_n=\gamma_0/\Phi(n)$ with $\Phi\in\LP$.
Both conclusions hold more generally for $\gamma_0=1-\delta$ whenever
$0<|\delta|<1/352$.
\end{thm}

Before the change at zero the interpolating function is
$1/\Gamma(1+8z)$, by the Weierstrass product. Multiplying a sequence by
a nonzero scalar or changing alternating signs preserves the zero count.
For a positive sequence these operations cannot remove the obstruction
below. The prescribed sign of the zeros in \eqref{eq:lp} is essential
to the interpolation question.

Bakan, Craven, Csordas and Golub \cite{bccg} obtained a characterization
under a bound on the growth of $\gamma_n^{1/n}$. Bakan and Ruscheweyh
\cite[Theorem~1 and Corollary~1]{br} proved the Laguerre representation
under determinacy assumptions that include the Carleman condition
$\sum_{n\ge1}\gamma_n^{-1/(2n)}=\infty$. For \eqref{eq:example}
Stirling's formula gives $\gamma_n^{-1/(2n)}\sim(e/(8n))^4$.
In Section~\ref{sec:measures} we give two different positive measures
representing each sequence in Theorem~\ref{th:main}.

The interpolation obstruction is short, so we prove it first. The main
issue is uniformity in the degree of $P$. We reduce the real-zero count
to positivity of initial Wronskians. Changing $\gamma_0$ changes one
column in each determinant. A partition of unity by reciprocal variables
cancels the factor equal to the size of the determinant. We then use a
single Cauchy random variable to compare all the remaining factors
simultaneously.

\section{The obstruction at the zeroth moment}\label{sec:obstruction}

For a positive sequence $v$ set
\[
 d_n(v)=\log v_n-2\log v_{n+1}+\log v_{n+2}\qquad(n\ge0).
\]
If $v_n=v_0/\Phi(n)$ with $\Phi$ as in \eqref{eq:lp}, then $d_n(v)$
are the moments of a finite positive measure on $[0,1]$ having no mass
at zero. Indeed, the linear terms cancel, the Gaussian gives a mass
$2a$ at one, and each $\alpha_j$ contributes
\begin{equation}\label{eq:lpmeasure}
 \log\frac{(n+\alpha_j+1)^2}{(n+\alpha_j)(n+\alpha_j+2)}
 =\int_0^1 y^{n+\alpha_j-1}\frac{(1-y)^2}{-\log y}\dd y .
\end{equation}
This follows by integrating $\int_0^1 y^{x-1}\dd y=1/x$ over two adjacent
unit intervals and subtracting. At $n=0$ the contribution is
$\log(1+1/(\alpha_j(\alpha_j+2)))\le\alpha_j^{-2}$, so the sum of
these absolutely continuous measures is finite.

For $v_n=(8n)!$ at every $n\ge0$, taking ratios of successive factorials gives
\[
 d_n(v)=\sum_{j=1}^8\log\left(1+\frac1{n+j/8}\right)
       =\sum_{j=1}^8\int_0^1 y^{n+j/8-1}
                    \frac{1-y}{-\log y}\dd y .
\]
Denote the resulting measure by $\mu$. For $\gamma_0=1-\delta$ only
$d_0$ changes. Thus the moments $d_n(\gamma)$ are represented by
\begin{equation}\label{eq:atom}
                    \mu+\log(1-\delta)\,\delta_0 ,
\end{equation}
where $\delta_0$ is unit mass at zero. A finite signed measure on
$[0,1]$ is determined by its moments by polynomial density.
For $\delta\ne0$ the atom in \eqref{eq:atom} is nonzero, contrary to
\eqref{eq:lpmeasure}. In particular it is negative in \eqref{eq:example}.

\section{An initial Wronskian criterion}\label{sec:wr}

Let $\theta=x\,d/dx$. For $H\in\R[x]$ define
\[
 D_m(H)=\det\left[\left.\theta^i T_\gamma(x^jH)\right|_{x=1}
                                    \right]_{0\le i,j<m}.
\]

\begin{lem}\label{lem:wr}
If $D_m(H)>0$ for every integer $m\ge1$ and every polynomial $H$
strictly positive on $\R$, then $\gamma$ is zero-diminishing.
\end{lem}
\begin{proof}
Put $F_j=T_\gamma(x^jH)$ and $H_s(x)=H(sx)$. The ordinary Wronskian
of the first $m$ functions satisfies
\[
                  \Wr(F_0,\ldots,F_{m-1})(s)=D_m(H_s).
\]
In fact $F_j(sx)=s^jT_\gamma(x^jH_s)(x)$. For $s\ne0$ the column
factors $s^j$ have product $s^{m(m-1)/2}$, equal to the determinant
of the triangular change from ordinary derivatives at $s$ to Euler
derivatives at $s$. Cancel these factors and use continuity at zero.
Thus all initial Wronskians are positive on $\R$.

Every nonzero linear combination of $F_0,\ldots,F_{m-1}$ has at most
$m-1$ real zeros counted with multiplicity. To see this, divide by
$F_0>0$ and differentiate. The product rule gives
\[
 \Wr\big((F_1/F_0)',\ldots,(F_\ell/F_0)'\big)
       =\frac{\Wr(F_0,\ldots,F_\ell)}{F_0^{\ell+1}} .
\]
Induction and Rolle's theorem with multiplicities give the bound.
If the derivative vanishes identically the quotient is a nonzero constant.

Up to an overall sign, write any nonzero real polynomial as $Hq$, where
$q$ is the product of all its real linear factors with multiplicities
and $H>0$ on $\R$. Apply the bound with $m=1+\deg q$.
\end{proof}

\section{A determinant with one changed column}\label{sec:det}

Write $d\rho(t)=e^{-t}\dd t$ on $(0,\infty)$. For our sequence
\[
             T_\gamma P(s)=\int P(st^8)\dd\rho(t)-\delta P(0).
\]
At $s=1$ the Euler derivative under the integral acts as
$(t/8)\,d/dt$ on $P(t^8)$. Moving it to the weight by integration by
parts gives the successive polynomials
\[
 p_0=1,\qquad p_{i+1}(t)=\tfrac18\big((t-1)p_i(t)-tp_i'(t)\big).
\]
The factor $t$ at zero and exponential decay at infinity remove all
boundary terms. The leading coefficient of $p_i$ is $8^{-i}$, and
$\int p_i\dd\rho=\ind_{\{i=0\}}$ by taking $P=1$. Therefore
\begin{equation}\label{eq:rowchange}
 \begin{aligned}
 M_m(H)&:=8^{m(m-1)/2}D_m(H)\\
 &=\det\left[\int t^i\big(t^{8j}H(t^8)
       -\delta H(0)\ind_{\{j=0\}}\big)\dd\rho(t)\right]_{0\le i,j<m}.
 \end{aligned}
\end{equation}
In the monomial basis the change in column zero is $-\delta H(0)i!$
in row $i$.

Put $k=m-1$ and take $r=(r_1,\ldots,r_k)\in(0,\infty)^k$. Define
\[
 U_r(t)=\prod_{j=1}^k(1-t/r_j),\qquad
 V_r(t)=\prod_{j=1}^k(1-t^8/r_j^8).
\]
Write $\Delta(r)=\prod_{i<j}(r_j-r_i)$, $r^8=(r_1^8,\ldots,r_k^8)$ and
\[
 d\nu_H(r)=\Delta(r)\Delta(r^8)
       \prod_{j=1}^k r_j^9 H(r_j^8)\dd\rho(r_j).
\]
This measure has strictly positive density off the diagonals. Use the
empty product convention, with a single point of mass one when $k=0$.

Expand the determinant in \eqref{eq:rowchange} by multilinearity, using
$t$ for column zero and $r_j$ for column $j\ge1$. In the unchanged
term symmetrize all $m$ variables. The two alternating factors are
$\Delta(t,r)$ and $\Delta(t^8,r^8)$ and the prefactor is $1/m!$.
For the subtracted term symmetrize only the $k$ variables $r_j$.
The second alternating factor is now
$\det[r_i^{8j}]_{1\le i,j\le k}=\Delta(r^8)\prod_j r_j^8$,
and the prefactor is $1/k!$. Since
$\Delta(t,r)=\Delta(r) U_r(t)\prod_j r_j$, we obtain
\begin{equation}\label{eq:first}
 M_m(H)=\frac1{m!}\int\left[
   \int H(t^8)U_r(t)V_r(t)\dd\rho(t)
   -m\delta H(0)\int U_r(t)\dd\rho(t)\right]\dd\nu_H(r).
\end{equation}

The factor $m$ would prevent a uniform estimate if we treated the
first integral as it stands. Assign to $t$ the weight
\[
 \omega(t;r)=\frac{t^{-1}}{t^{-1}+\sum_j r_j^{-1}}
            =\frac1{1+\sum_j t/r_j}.
\]
The $m$ corresponding weights sum to one. The entire unchanged integrand,
including the density in $r$, is symmetric in all $m$ variables.
In its integral we can therefore multiply by $m\omega(t;r)$ without
changing the value. With
\[
 I_H(r)=\int\omega(t;r)H(t^8)U_r(t)V_r(t)\dd\rho(t)
\]
equation \eqref{eq:first} becomes
\begin{equation}\label{eq:share}
 M_m(H)=\frac1{k!}\int
   \left[I_H(r)-\delta H(0)\int U_r(t)\dd\rho(t)\right]\dd\nu_H(r).
\end{equation}

\begin{prop}\label{prop:comparison}
For every $k\ge0$, every $r\in(0,\infty)^k$ and every $H>0$ on $\R$,
\begin{equation}\label{eq:goal}
 I_H(r)\ge \frac{H(0)}{352}\int |U_r(s)|\dd\rho(s).
\end{equation}
\end{prop}

Since $U_r V_r\ge0$ on the positive ray, the left side is nonnegative.
The key point is that the constant on the right is independent of
$k$, the locations $r_j$, and the degree of $H$.

\section{The two Vandermonde factors}\label{sec:log}

Let $X$ have the standard Cauchy density $1/(\pi(1+x^2))$ on $\R$.
Put $T=|X|^{1/4}$ and $c=5/4$. We use the identities
\begin{equation}\label{eq:cauchy}
 \E |X|^\eta=\sec(\pi\eta/2)\quad(-1<\eta<1),\qquad
 \E\log|X-z|=\log\max\{|z+i|,|z-i|\}.
\end{equation}
The first is the beta integral. For the second take $X=\tan\theta$,
with $\theta$ uniform on $(-\pi/2,\pi/2)$, and write
$X=-i(e^{2i\theta}-1)/(e^{2i\theta}+1)$. Jensen's formula for the
linear numerator of $X-z$ and for its denominator gives the identity.
In particular, factoring a polynomial $F$ over $\C$ gives
\begin{equation}\label{eq:poisson}
                  \E\log|F(X)|\ge\log|F(0)|,
\end{equation}
since $\max\{|z+i|,|z-i|\}\ge |z|$. All logarithmic singularities
of a nonzero polynomial here are integrable.

\begin{lem}\label{lem:factor}
For $u\ge0$ one has
\begin{equation}\label{eq:log}
 \E\log|(1-uT)(1-u^8T^8)|
           \ge \log|1-cu|+\log(1+u/200).
\end{equation}
\end{lem}
\begin{proof}
The cases $u=0$ and $cu=1$ are immediate. Since $T^8=X^2$, factoring
$1-u^8X^2$ and applying \eqref{eq:cauchy} gives
$\E\log|1-u^8T^8|=\log(1+u^8)$. Use
$1-v^8=(1-v)(1+v)(1+v^2)(1+v^4)$ to write the left side of
\eqref{eq:log} as
\[
            2\log(1+u^8)-\sum_{\ell\in\{1,2,4\}}
                       \E\log(1+u^\ell T^\ell).
\]
Concavity and \eqref{eq:cauchy} bound the first two terms in the sum by
$\log(1+109u/100)$ and $\log(1+71u^2/50)$, since
$\sec(\pi/8)<109/100$ and $\sec(\pi/4)<71/50$.

\medskip
\noindent\emph{The absolute value in the last term.}
Put $J(x)=\E\log(1+x|X|)$. We claim
\begin{equation}\label{eq:J}
 J(u^4)\le
 \begin{cases}
  8u^3/5,&0\le u\le5/8,\\
  \log\big(\sqrt2(1+u^4)\big),&u\ge5/8.
 \end{cases}
\end{equation}
For $x>0$, integration by partial fractions gives
\[
 J'(x)=\frac2\pi\int_0^\infty\frac{r\dd r}{(1+xr)(1+r^2)}
       =\frac{x-(2/\pi)\log x}{1+x^2}.
\]
Tonelli's theorem applied to the nonnegative derivative inside the
expectation justifies integration from zero. For $0<x\le1$ this yields
$J(x)\le x^2/2+(2/\pi)x(1-\log x)$. Set $x=u^4$ and divide by $u^3$.
The first bound follows from
$u(1-4\log u)\le4e^{-3/4}<2$ and $(5/8)^5/2+4/\pi<8/5$.
For the second use $(1+y)^2\le2(1+y^2)$ and
$\E\log(1+u^8X^2)=2\log(1+u^4)$ from \eqref{eq:cauchy}.

\medskip
\noindent\emph{A rational polynomial certificate.}
Set
\[
 W(u)=(1-5u/4)(1+109u/100)(1+71u^2/50)(1+u/200).
\]
It now suffices to show $(1+u^8)^2 e^{-J(u^4)}\ge |W(u)|$.
On $[0,5/8]$, $W$ is positive and $e^{-J(u^4)}\ge1-8u^3/5$.
On $[5/8,\infty)$ use the second bound in \eqref{eq:J} and square
both sides. Thus it suffices that the following two polynomials be
nonnegative on the indicated intervals, with $Q$ continued at zero.
\begin{align*}
 Q(u)&=(1-8u^3/5-W(u))/u &&(0\le u\le5/8),\\
 P(u)&=(1+u^8)^4-2(1+u^4)^2W(u)^2 &&(5/8\le u).
\end{align*}
For $L(u)=\sum_{i=0}^d L_i u^i$ and $l<h<\infty$, form
\[
                   (1+v)^d L\left(\frac{l+hv}{1+v}\right).
\]
Its coefficient of $v^j$ is
\begin{equation}\label{eq:cert}
 b_j=\sum_{i=0}^d L_i\sum_{a=0}^{\min(i,j)}
       \binom ia l^{i-a}h^a\binom{d-i}{j-a},
\end{equation}
where binomial coefficients outside range vanish and $0^0=1$.
For $h=\infty$ use $L(l+v)$, so
$b_j=\sum_{i=j}^d L_i\binom ij l^{i-j}$. Substitution gives the
following integer lower bounds. The last column is rounded down.
\begin{center}
\begin{tabular}{@{}cccrr@{}}
\toprule
$L$ & $l$ & $h$ & $d+1$ & $\lfloor100\min_j b_j\rfloor$\\
\midrule
$Q$ & $0$ & $1/4$ & 5 & 8\\
$Q$ & $1/4$ & $1/2$ & 5 & 2\\
$Q$ & $1/2$ & $5/8$ & 5 & 2\\
\addlinespace[2pt]
$P$ & $5/8$ & $4/5$ & 33 & 22\\
$P$ & $4/5$ & $1$ & 33 & 185\\
$P$ & $1$ & $11/10$ & 33 & 308\\
$P$ & $11/10$ & $\infty$ & 33 & 100\\
\bottomrule
\end{tabular}
\end{center}
All coefficients are positive, so substitution of $v\ge0$ and continuity
at the finite endpoints give both inequalities. This proves \eqref{eq:log}.
\end{proof}

\section{A bound uniform in the number of variables}\label{sec:uniform}

\begin{proof}[Proof of Proposition~\ref{prop:comparison}]
Fix $s>0$ and make the random substitution $t=sT/c$. The same $T$
occurs in every factor. With $u_j=s/(cr_j)$ we have $t/r_j=u_jT$.
Since $t^8=(s/c)^8X^2$, applying \eqref{eq:poisson} to the polynomial
$H((s/c)^8X^2)$ gives
\[
                        \E\log H(t^8)\ge\log H(0).
\]
For the weight, Jensen's inequality gives
\begin{align*}
 -\E\log\omega(t;r)
   &\le \log\left(1+\E T\sum_j u_j\right)\\
   &\le \log 256+\sum_j\log(1+u_j/200).
\end{align*}
Indeed $256\prod_j(1+u_j/200)\ge 256+(256/200)\sum_j u_j$
and $256/200>109/100>\E T$. The sum of logarithms on the right is
exactly the gain in \eqref{eq:log} summed over all $j$. Also $\E t\le s$
because $\E T<c$. Adding the estimates and applying Jensen's inequality
to the exponential yields
\begin{equation}\label{eq:expect}
 \E\big[\omega(t;r)H(t^8)U_r(t)V_r(t)e^{-t}\big]
       \ge \frac{H(0)}{256}|U_r(s)|e^{-s}.
\end{equation}
If $U_r(s)=0$ this holds by nonnegativity. Otherwise all logarithms
have finite expectations by \eqref{eq:cauchy}, \eqref{eq:J} and
$\E T<\infty$.

Integrate \eqref{eq:expect} over $s>0$. Tonelli's theorem and
$ds=(c/T)\,dt$ give
\[
 c\,\E(T^{-1})I_H(r)
         \ge \frac{H(0)}{256}\int |U_r(s)|\dd\rho(s).
\]
Finally $\E(T^{-1})=\sec(\pi/8)<11/10$ and
$256\cdot(5/4)\cdot(11/10)=352$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
The bracket in \eqref{eq:share} is at least
\[
     (1/352-|\delta|)H(0)\int |U_r(s)|\dd\rho(s)>0 .
\]
Thus $M_m(H)>0$ for every $m$ and $H>0$ on $\R$. Equation
\eqref{eq:rowchange} and Lemma~\ref{lem:wr} give \eqref{eq:zd}.
Section~\ref{sec:obstruction} proves failure of interpolation for
$\delta\ne0$. Taking $\delta=1/512$ gives \eqref{eq:example}.
\end{proof}

\section{Two explicit representing measures}\label{sec:measures}

The signed measure in \eqref{eq:atom} represents the logarithmic
second differences. The original sequence itself has multiple positive
representing measures on $[0,\infty)$. We give them explicitly.

\begin{prop}\label{prop:indet}
For $|\delta|<1/352$ the Stieltjes moment problem for $\gamma$ is
indeterminate.
\end{prop}
\begin{proof}
Let $\varphi=\pi/8$, $R=\sec\varphi$, $z_\theta=R e^{i\theta}$ and
\[
 g(t)=\frac1{2\varphi}\int_{-\varphi}^{\varphi}
                     z_\theta e^{-z_\theta t}\dd\theta .
\]
Conjugate symmetry makes $g$ real, and $\Re z_\theta\ge1$ gives
$|g(t)|\le R e^{-t}$. By absolute convergence and the elementary
Laplace integral,
\[
 \int_0^\infty t^{8n}g(t)\dd t
   =\frac{(8n)!R^{-8n}}{2\varphi}
       \int_{-\varphi}^{\varphi}e^{-8in\theta}\dd\theta
   =\ind_{\{n=0\}} .
\]
Thus $g$ changes just the zeroth moment. On the other hand
$h(t)=e^{-t}\sin(t\tan\varphi-\varphi)$ has every eighth-power
moment zero. Indeed its integral against $t^{8n}$ is the imaginary
part of
\[
          \frac{e^{-i\varphi}(8n)!}{(1-i\tan\varphi)^{8n+1}},
\]
whose phase is $8n\varphi=n\pi$. The two densities
\[
                 e^{-t}-\delta g(t)\ \pm\ \tfrac12 h(t)
\]
are bounded below by $(1/2-|\delta|R)e^{-t}>0$. Their pushforwards
under $t\mapsto t^8$ represent $\gamma$. They are distinct since this
map is injective on $(0,\infty)$ and $h$ is not identically zero.
\end{proof}

\end{document}